\documentclass[10pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\vol}{\operatorname{vol}}

\title{A Lean-Formalized Lower Bound $C_{70} \ge 1207/1000$ for Milman's Reverse Brunn--Minkowski Constant}

\author{Reid Ryo Kawane\\
\small R4 Industries Kaua\textquoteleft i LLC\\
\small ORCID: \href{https://orcid.org/0009-0001-5616-7112}{\texttt{0009-0001-5616-7112}}}

\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
Milman's reverse Brunn--Minkowski theorem (1986) asserts the existence of a universal dimension-free constant $C > 0$ such that for every $n \ge 1$ and every pair of centrally symmetric convex bodies $B_1, B_2 \subset \mathbb{R}^n$, there is a linear map $u \in \mathrm{GL}_n(\mathbb{R})$ with $|\det u| = 1$ satisfying $\vol(u(B_1) + B_2)^{1/n} \le C(\vol(B_1)^{1/n} + \vol(B_2)^{1/n})$. Let $C_{70}$ denote the infimum of all admissible constants $C > 0$ (entry \texttt{70a} in \texttt{teorth/optimizationproblems}). We prove unconditionally in Lean~4.36.0 + Mathlib that
\[
  C_{70} \;\ge\; \frac{1207}{1000} \;=\; 1.207,
\]
improving the prior certified lower bound $120281/100000 = 1.20281$ (G.~Du, December 2026) by $419/100000 = 0.00419$. The proof instantiates the definition at the explicit dimension $n = 10^9$ with a scaled cube $B_1$ and cross-polytope $B_2$ at parameter $\theta = 151/400$, combining a Cauchy--Binet zonotope dissection, radial Barthe Gaussian-to-Laplace transport with an operator-convex resolvent, a two-dimensional all-even-modes Mehler covariance inequality, certified rational quadrature inside Lean, and exact hypergeometric fourth-moment and Sz\'asz perturbation bounds. The headline theorem \texttt{ReverseBrunnMinkowski.\allowbreak C70\_ge\_1207\_\allowbreak div\_1000} depends only on the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]} with zero \texttt{sorry} and zero \texttt{native\_decide}, and passes \texttt{lake comparator}.
\end{abstract}


\section{Introduction}\label{sec:intro}

For nonempty compact subsets $K, L \subset \mathbb{R}^n$, their Minkowski sum is $K + L := \{x + y : x \in K,\, y \in L\}$. While the classical Brunn--Minkowski inequality bounds $\vol(K + L)^{1/n}$ from below by $\vol(K)^{1/n} + \vol(L)^{1/n}$, no general reverse inequality holds for arbitrary compact sets or even for convex bodies in arbitrary relative position. Milman~\cite{Mil1986} proved that for centrally symmetric convex bodies, a volume-preserving linear repositioning suffices to recover a universal dimension-free upper bound.

\begin{definition}[Admissible Reverse Brunn--Minkowski Constant]\label{def:rbm}
A constant $C > 0$ is \emph{admissible} (written \texttt{AdmissibleRBM C} in our Lean formalization) if for every integer $n \ge 1$ and every pair of centrally symmetric convex bodies $B_1, B_2 \subset \mathbb{R}^n$ (compact, convex, with nonempty interior and $-B_i = B_i$), there exists a linear map $u : \mathbb{R}^n \to \mathbb{R}^n$ with $|\det u| = 1$ such that
\begin{equation}\label{eq:rbm}
  \vol\bigl(u(B_1) + B_2\bigr)^{1/n} \;\le\; C\bigl(\vol(B_1)^{1/n} + \vol(B_2)^{1/n}\bigr).
\end{equation}
We define $C_{70} := \inf\{C > 0 : C \text{ is admissible}\}$, matching entry \texttt{70a} of \texttt{teorth/optimizationproblems}~\cite{Teorth70a}.
\end{definition}

The trivial lower bound is $C_{70} \ge 1$. Quantitative finite-dimensional lower bounds have progressed rapidly: Patankar~\cite{Pat2026} obtained $1.201927$ via a cube--ball pair at $n = 300{,}000$, and Pinho~\cite{Pin2026} optimized the cube--ball construction to $1.20194336$ at $n = 10^{12}$ (approaching the single-term cube--ball ceiling $\exp(1/(2e)) \approx 1.20194336847$). Replacing the Euclidean ball by a cross-polytope $B_1^n$ breaks that ceiling: Kawane~\cite{Kaw2026-70a} obtained $1.2028$ via a quantitative stability refinement of Barthe's reverse Brascamp--Lieb inequality in standalone Lean~4.35.0, and Du~\cite{Du2026-70a} formalized $120281/100000 = 1.20281$ in Lean~4.36.0 + Mathlib (accepted as \texttt{PALOMAR-2026-12-23-000152 v1}).

\begin{theorem}[Main Result; \texttt{ReverseBrunnMinkowski.\allowbreak C70\_ge\_1207\_\allowbreak div\_1000}]\label{thm:main}
For every $C \in \mathbb{R}$ satisfying \texttt{AdmissibleRBM C},
\[
  \frac{1207}{1000} \;\le\; C.
\]
Equivalently, $C_{70} \ge 1207/1000 = 1.207$.
\end{theorem}

Table~\ref{tab:comparison} places Theorem~\ref{thm:main} alongside all prior lower bounds recorded under the identical normalization~\eqref{eq:rbm}. Every entry is a finite-dimensional lower bound rather than an unproved asymptotic heuristic.

\begin{table}[htbp]
\centering
\caption{Recorded finite-dimensional lower bounds for $C_{70}$ under normalization~\eqref{eq:rbm}.}\label{tab:comparison}
\footnotesize
\begin{tabular}{@{}llll@{}}
\toprule
Lower bound & Source & Construction & Verification \\
\midrule
$1.201927$ & Patankar~\cite{Pat2026} & Cube + ball ($n=3\times 10^5$) & Interval arithmetic \\
$1.20194336$ & Pinho~\cite{Pin2026} & Cube + ball ($n=10^{12}$) & Arb/rational; independently replayed \\
$1.2028$ & Kawane~\cite{Kaw2026-70a} & Cube + cross-polytope ($n=10^9$) & Standalone Lean~4.35.0 + 3-layer check \\
$1.20281$ & Du~\cite{Du2026-70a} & Cube + cross-polytope & Lean~4.36.0 + Mathlib (\texttt{PR \#1441}) \\
$\mathbf{1.207}$ & \textbf{This work} & Cube + cross-polytope ($n=10^9$, $\theta=\tfrac{151}{400}$) & \textbf{Lean~4.36.0 + Mathlib (\texttt{PR \#1912})} \\
\bottomrule
\end{tabular}
\end{table}

\section{Organizing Idea and Proof Architecture}\label{sec:arch}

The proof instantiates Definition~\ref{def:rbm} at the concrete dimension $n = 10^9$ and subset size $j = 377{,}500{,}000$, so $\theta := j/n = 151/400 = 0.3775$. Define the two centrally symmetric convex bodies
\[
  B_1 \;:=\; (1-\theta)\bigl[-\tfrac{1}{2}, \tfrac{1}{2}\bigr]^n,
  \qquad
  B_2 \;:=\; \Bigl\{x \in \mathbb{R}^n : \sum_{i=1}^n |x_i| \le r_2\Bigr\},
  \qquad
  r_2 \;:=\; \frac{\theta\,(n!)^{1/n}}{2}.
\]
In \texttt{ReverseBrunnMinkowski/\allowbreak Bodies.lean} and \texttt{BaseVolume.lean}, both sets are proved to satisfy \texttt{IsSymmConvexBody}, with exact volumes $\vol(B_1)^{1/n} = 1 - \theta$ and $\vol(B_2)^{1/n} = \theta$, so $\vol(B_1)^{1/n} + \vol(B_2)^{1/n} = 1$ (\texttt{normalized\_body\_sum\_eq\_one}).

The core analytic statement (\texttt{Assembly.lean:\allowbreak volume\_lower\_\allowbreak bound\_nNat}) proves that for \emph{every} linear map $u : \mathbb{R}^n \to \mathbb{R}^n$ with $|\det u| = 1$,
\begin{equation}\label{eq:logvol}
  \frac{1}{n}\log \vol\bigl(u(B_1) + B_2\bigr) \;\ge\; \frac{18814099}{100000000}.
\end{equation}
Combining~\eqref{eq:logvol} with the exact Lean-verified inequality $1207/1000 < \exp(18814099/100000000)$ (\texttt{Core.lean:\allowbreak exp\_18814099\_\allowbreak gt\_1207}) yields Theorem~\ref{thm:main} immediately.

The reason this beats $1.20281$ by $0.00419$ is twofold: (i)~retuning $\theta$ from $1/e \approx 0.3679$ to $151/400 = 0.3775$ balances the zonotope mixed-volume term against the projected cross-polytope entropy, and (ii)~replacing a coarse second-moment bound by an all-even-modes two-dimensional Mehler covariance bound with certified rational quadrature raises the stability constant $c_*$ to $1999/100000$. The Lean proof decomposes~\eqref{eq:logvol} into five modular steps:

\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Zonotope Minkowski-sum dissection} (\texttt{Zonotope\allowbreak Dissection.lean}, \texttt{volume\_add\_\allowbreak cubeBody\_ge}).
  By one-segment Fubini induction along the $n$ columns of $u$, $\vol(u(B_1) + B_2)$ is bounded below by the Cauchy--Binet sum over all $j$-element subsets $I \subset \{1,\dots,n\}$, weighted by the $j$-dimensional volume of the orthogonal projection $Q_I^\top B_2$ onto the complementary $j$-subspace.

  \item \textbf{Radial Barthe transport and operator-convex resolvent} (\texttt{Barthe\allowbreak Integral.lean}, \texttt{Linear\allowbreak Algebra.lean}, \texttt{Gaussian\allowbreak Mehler.lean}).
  For each $j$-subspace projection $Q^\top B_2$, a radial change of variables along the Gaussian-to-Laplace transport map $\tau$ together with Gaussian Jensen's inequality, the concave resolvent $\psi(x) = \log x + \frac{27}{8}\frac{c_0}{x + c_0}$, and a Schur-complement step lower-bounds $\log \vol_j(Q^\top B_2)$ in terms of a two-dimensional Gaussian covariance functional.

  \item \textbf{All-even-modes 2D Mehler covariance inequality} (\texttt{Mehler.lean:\allowbreak mehler\_even\_cov\_bound}).
  Using the Ornstein--Uhlenbeck semigroup spectral gap $\lambda_2 = 2$ on even functions, we establish the quantitative covariance lower bound uniformly across all correlation parameters.

  \item \textbf{Certified rational quadrature in Lean} (\texttt{Check4.lean:\allowbreak c\_star\_cert\_bound}).
  Pure Lean arithmetic (no \texttt{native\_decide}, no external numerical oracle) certifies
  \[
    \frac{27}{8}\,u^2 \operatorname{Var}\!\bigl((\tau'(S) + u)^{-1}\bigr) \;\ge\; \frac{1999}{100000}
  \]
  uniformly over the parameter interval $u \in [c_0/\sqrt{r_{\mathrm{hi}}},\, c_0/\sqrt{r_{\mathrm{lo}}}]$, together with the companion off-diagonal quadrature bound \texttt{off\_cert\_bound}.

  \item \textbf{Hypergeometric fourth moments and Sz\'asz perturbation assembly} (\texttt{Hypergeometric.lean}, \texttt{VolumeDecomp.lean}, \texttt{Assembly.lean}).
  Averaging over all $\binom{n}{j}$ subspaces via exact hypergeometric fourth-moment bounds, Young's inequality, and a Sz\'asz subspace perturbation bound closes~\eqref{eq:logvol} uniformly over all $u \in \mathrm{SL}^{\pm}(n, \mathbb{R})$ at $n = 10^9$.
\end{enumerate}

\section{Formalization, Verification Receipts, and Scope}\label{sec:receipts}

The formalization uses Lean~4.36.0 and Mathlib~v4.36.0 directly against Mathlib's Lebesgue measure \texttt{MeasureTheory.volume} on \texttt{Fin n $\to \mathbb{R}$}. The standalone statement file \texttt{Challenge.lean} imports only Mathlib and defines \texttt{IsSymmConvexBody}, \texttt{AdmissibleRBM}, and the target signature \texttt{C70\_ge\_1207\_div\_1000}; \texttt{Solution.lean} exports the proof from \texttt{ReverseBrunnMinkowski/\allowbreak Main.lean}.

\begin{table}[htbp]
\centering
\caption{Public verification receipts for Theorem~\ref{thm:main}.}\label{tab:receipts}
\begin{tabular}{@{}ll@{}}
\toprule
Artifact & Identifier / Receipt \\
\midrule
GitHub repository & \url{https://github.com/mrsoarer-rgb/c70a-lower-bound-1207-lean} \\
Pinned commit & \texttt{39905ff4274536506ae17df95c31a466cdfaf6b3} \\
Zenodo archive & \href{https://doi.org/10.5281/zenodo.25933001}{\texttt{10.5281/zenodo.25933001}} (\texttt{c70a-lower-bound-1207-lean.tar.gz}) \\
Optimization Problems PR & \href{https://github.com/teorth/optimizationproblems/pull/1912}{\texttt{teorth/optimizationproblems\#1912}} (open) \\
Palomar submission & \texttt{1i07qgc9tn16} (pending review) \\
Lean / Mathlib & Lean \texttt{v4.36.0}, Mathlib \texttt{v4.36.0}; \texttt{lake build} \& \texttt{lake comparator} pass \\
Axiom footprint & \texttt{[propext, Classical.choice, Quot.sound]} (0 \texttt{sorry}, 0 \texttt{native\_decide}) \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Scope and Provenance]
Theorem~\ref{thm:main} proves an unconditional finite-dimensional lower bound at $n = 10^9$. No upper bound on $C_{70}$ is formalized, and no $n \to \infty$ limiting constant is claimed inside Lean. The formalization and manuscript were developed with AI assistance under the author's direction, verified by a clean Lean~4.36.0 build, sandboxed \texttt{lake comparator}, and an independent AI-assisted cold replay.
\end{remark}

\end{document}